\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\vol}{\operatorname{Vol}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}

\title{Graded Quotient Asymptotics and Uniform Sublevel Crossovers after Constrained Optimization}
\author{Atsuo Sadahiro}
\date{13 December 2026 --- v1.0.0-RC1}
\begin{document}
\maketitle
\begin{abstract}
We study target-space sublevel volumes of minimized costs. For finite positive sums of powers of linear forms, a filtration of the target dual space by intersections with energy row spans determines the multiplicities of the effective degrees. In adapted coordinates we prove a compact-uniform graded quotient limit, a quantitative error bound, and an explicit volume coefficient. A first-variation formula shows that the leading linear interlayer coupling cancels in the target volume, improving the volume error rate. For a restricted quadratic fiber we derive the next volume coefficient and an explicit sign-changing quartic family, with a unique finite-tolerance threshold and its small- and large-tolerance limits. Weighted-compatible analytic energy rows and curved target fibers admit a corresponding local limit, including critical nonlinear jets that can couple layers and destroy uniqueness. Exact elimination of quadratic internal variables identifies a reduced residual and an unrestricted quadratic target block. For a specific two-variable polynomial family with a degenerating quadratic residual, we then derive a uniform moving-parameter sublevel crossover, its signed sharp tails, and a dimension-independent lift through quadratic target sections. A stronger effective-budget bound and a two-correction exponential-profile expansion apply even with an increasing number of quadratic targets. The results are restricted to the stated model classes; they do not establish general resolution of singularities, arbitrary nonlinear optimization, or physical device yield.
\end{abstract}
\noindent\textbf{Status.} Preprint candidate v1.0.0-RC1. Nonformal; priority and independent expert review remain open.\par

\section{Setting and scope}
For a cost $\Phi$ and a target map $G$, we study $E(x)=\inf_{G(z)=x}\Phi(z)$ and the Lebesgue volume of $\{x:E(x)\le t\}$. This is the volume of a projected energy sublevel, not an integral of fiber volumes, a statistical probability, or an experimentally validated design yield. We distinguish scalar linear observations, simultaneous target vectors, and rays in target space. First we give a mixed-degree quotient theorem and its nonlinear extension. We then analyze one explicit family outside the weighted-compatible regime after exact quadratic elimination. The connection between the two parts is constructive, not a claim that all graded quotients have the crossover of Section~\ref{sec:cross}.

Homogeneous infimal projections and intrinsic-volume identities are studied by L\^e and Nguyen-Dang \cite{le}. Variational convergence \cite{braides,dalmaso} and weighted coordinates \cite{choi} are established tools. Classical local zeta and sublevel stability theory \cite{phong,greenblatt}, including ideal-theoretic computations of power-log orders \cite{lin}, is relevant to the second part. We do not claim novelty for these general tools. The common-degree setting and compatible block decomposition discussed in \cite[Sec.~4.4]{le} are adjacent precedents; our separation is instead a limit of a mixed-degree quotient with coupled rows and fibers. Classical exponential-integral identities and computational volume formulas for homogeneous costs are developed in \cite{lasserre}. Perturbative volume corrections at non-degenerate minima, including competing cubic and quartic effects, are also studied in \cite{ronnback}; the present cancellation uses distinct anisotropic layers and optimized linear fibers. We do not claim that the envelope expansion or radial integration method is new in isolation. The questions here are the explicit mixed-degree target filtration, uniform feasible correction for weighted curved constraints, and explicit relative crossover and correction formulas in the specified residual family. A comprehensive theorem-by-theorem priority comparison is still required.

\section{Mixed-degree linear quotients}\label{sec:graded}
Let $\Phi(z)=\sum_i c_i|a_i z|^{q_i}$, with finitely many real rows $a_i$, $c_i>0$, $q_i>1$, and let $E(x)=\min_{Bz=x}\Phi(z)$. Assume $B$ has row rank $k$ and $\operatorname{row}B\subset V=\operatorname{span}\{a_i\}$. Restrict the state to $V$ (identifying rows with vectors using the Euclidean inner product). On this space $\Phi$ is strictly convex and coercive. Write the distinct degrees as $p_1<\cdots<p_s$, and set
\[
 V_j=\operatorname{span}\{a_i:q_i\le p_j\},\quad V_0=0,\qquad
 U_j=\{\lambda\in\R^k:\lambda^T B\in V_j\}.
\]
Define $n_j=\dim V_j-\dim V_{j-1}$, $d_j=\dim U_j-\dim U_{j-1}$. By the intersection formula,
\begin{equation}\label{eq:rank}
\dim U_j=k+\rank A_{\le j}-\rank\begin{pmatrix}A_{\le j}\\B\end{pmatrix},
\end{equation}
where $A_{\le j}$ contains the energy rows through level $j$. In particular the degrees with multiplicities $d_j$ are independent of invertible linear changes of state and target coordinates. Choose a target-dual basis adapted to $U_j$, with these basis vectors as the rows of $L$. Set $\eta=Lx$. Choose state coordinates $u_j$ by extending a basis of $V_{j-1}$ using actual rows of degree $p_j$. Then rows of degree $p_j$ are $\sum_{l\le j}A_{il}u_l$ and the $j$-th block of $LBz$ is $\sum_{l\le j}C_{jl}u_l$. The diagonal $C_{jj}$ has row rank $d_j$: a relation among the new rows in the quotient $V_j/V_{j-1}$ would put a nonzero combination of the new target-dual basis vectors in $U_{j-1}$.

Let $D_t^X=\diag(t^{1/p_j}I_{d_j})$ and $D_t^Z=\diag(t^{1/p_j}I_{n_j})$. Omit empty blocks. Put
\[
f_j(w_j)=\sum_{i:q_i=p_j}c_i|A_{ij}w_j|^{p_j},\qquad
 e_j(\xi_j)=\min_{C_{jj}w_j=\xi_j} f_j(w_j).
\]
Each nonempty state block includes selected coordinate rows. Thus $f_j$ is coercive and strictly convex, and $e_j$ is continuous, positive off zero, even, strictly convex and $p_j$-homogeneous. For $d_j=0$ its minimum is zero. Existence follows from coercivity; continuity follows from a fixed linear right inverse and compactness. Strict convexity follows by comparing minimizing states at distinct targets.
\begin{theorem}[Graded quotient limit]\label{thm:graded}
For $s\ge2$ let $\gamma=\min_{j<s}(1/p_j-1/p_{j+1})>0$. Uniformly for $\xi$ in any compact set,
\begin{equation}\label{eq:graded}
 t^{-1} E(L^{-1}D_t^X\xi)=\sum_j e_j(\xi_j)+O(t^\gamma).
\end{equation}
For a single degree the equality is exact. Scaled minimizing states converge uniformly on compact target sets to the unique blockwise minimizer. If $v_j$ is the unit-sublevel volume of $e_j$ for $d_j>0$ and $\alpha=\sum_j d_j/p_j$, then
\begin{equation}\label{eq:volgrad}
\vol\{E\le t\}=|\det L|^{-1}t^\alpha
\left[\frac{\prod_{d_j>0}v_j\Gamma(1+d_j/p_j)}{\Gamma(1+\alpha)}+O(t^\gamma)\right],
\end{equation}
with no remainder needed in the single-degree case.
\end{theorem}
\begin{proof}
Scale $u=D_t^Z w$. The normalized objective and target map are exactly
\[
 F_t(w)=\sum_j\sum_{i:q_i=p_j}c_i\left|\sum_{l\le j}t^{1/p_l-1/p_j}A_{il}w_l\right|^{p_j},\qquad
 (C(t)w)_j=\sum_{l\le j}t^{1/p_l-1/p_j}C_{jl}w_l.
\]
On bounded boxes these are $O(t^\gamma)$ close to $F_0=\sum f_j$ and $C_0=\diag(C_{jj})$. The costs are uniformly Lipschitz on such boxes. Choose a right inverse $R$ of $C_0$. The right inverse $R(C(t)R)^{-1}$ of $C(t)$ is bounded for small $t$. The selected energy rows ensure $F_t(w)\ge c\sum_{j,a}|w_{j,a}|^{p_j}$ with a fixed $c>0$. Test a bounded feasible state for $C_0 w=\xi$ after correcting it by the bounded right inverse; this gives a uniform bound on finite minima. Correct a limiting minimizer to a finite feasible state and a finite minimizer to a limiting feasible state. Each correction has size $O(t^\gamma)$ on the resulting common bounded box, so the two tests prove \eqref{eq:graded}. Compactness, strict convexity and continuity of the limiting minimizing-state map give the uniform convergence claim.

The scaled unit sublevels are in a fixed compact box by the same selected-row bound and the bounded scaled target maps. The limiting value has bounded unit sublevel and satisfies $E_0(D_c^X\xi)=cE_0(\xi)$. Hence \eqref{eq:graded} sandwiches scaled sublevels between $E_0\le1\pm C t^\gamma$, proving the volume rate. By homogeneity, the pushforward of Lebesgue measure under each $e_j$ has density $v_j(d_j/p_j) r^{d_j/p_j-1}$ for $r>0$. Integrating their product over $\sum r_j\le1$ gives the beta-integral constant in \eqref{eq:volgrad}.
\end{proof}
\begin{corollary}[Scalar and mixed-ray degrees]
For nonzero $\lambda\in U_j\setminus U_{j-1}$, the scalar quotient with target $\lambda^T Bz=x$ is asymptotic to $C|x|^{p_j}$ with $C>0$. If $b\notin V$, the separate scalar target $bz=x$ can instead be attained in $V^\perp$ at zero cost. For prescribed adapted vector paths $\eta_j=t^{\beta_j}v_j$, $\beta_j>0$, not all $v_j$ zero, the energy is asymptotic to
\[
 t^M\sum_{j:p_j\beta_j=M}e_j(v_j),\qquad M=\min_{j:v_j\ne0}p_j\beta_j,
\]
where the sum omits zero blocks.
\end{corollary}
\begin{proof}Apply Theorem~\ref{thm:graded} to the scalar target in the first claim; its only nonempty target layer is $j$. For the vector claim use $t^M$ as the dilation scale; the normalized target converges to the vector of contributing blocks. The zero-cost assertion follows by choosing a state in the kernel of all energy rows with the prescribed scalar target.\end{proof}
\begin{example}[Hidden low-order combination]
For $\Phi=z_1^2/2+z_2^4/4$, $x_1=z_1+z_2$, $x_2=z_2$, each scalar target alone has degree four, but $x_1-x_2$ has degree two. The joint value is exactly $(x_1-x_2)^2/2+x_2^4/4$ and its volume exponent is $3/4$, not $1/2$. In a genuine relaxation, use $\Phi=(z_1^2+z_2^2)/2+((z_1+z_3)^4+z_4^4)/4$, with targets $z_1+z_2,z_3+z_4$. The limit at scaled target $(a,b)$ is $a^2/4+b^4/32$. In adapted state coordinates the scaled constraints are $w_1+w_2=a$ and $-\rho w_1+w_3+w_4=b$, $\rho=t^{1/4}$. For fixed nonzero $u,h_0$, take $a=2u+\rho h_0^3$, $b=2h_0-\rho u$. The state $(u,u+\rho h_0^3,h_0,h_0)$ satisfies stationarity with multipliers $u+\rho h_0^3,h_0^3$ and hence is optimal. Subtracting the limiting value at this actual target gives $\rho u h_0^3+O(\rho^2)$. The rate in \eqref{eq:graded} is sharp for this model on suitable compact sets.
\end{example}

\subsection{Cancellation of the first volume correction in the linear model}
The pointwise rate in Theorem~\ref{thm:graded} need not be the rate of the volume. The separate sign symmetries of the limiting blocks give a stronger volume bound, even when the target has a nontrivial internal fiber. Assume $k\ge1$ and $s\ge2$. Put
\[
 m=\max(2,p_s),\quad \theta=\min(1,p_1-1),\quad
 \delta=\min\{\gamma\theta/m,\ g_2-\gamma\},
\]
where $g_2$ is the smallest gap $1/p_l-1/p_j$ strictly larger than $\gamma$ among $l<j$; use $g_2=+\infty$ if there is none. In particular $0<\delta\le\gamma$. Write $C_1$ for the block matrix containing $C_{jl}$ at the gaps equal to $\gamma$ and zero elsewhere. Choose a block-diagonal right inverse $R$ of $C_0$. For the degree-$p_j$ rows put $b_i=A_{ij}w_j$ and define
\begin{align*}
 P_1(w)&=\sum_j\sum_{i:q_i=p_j} c_i p_j |b_i|^{p_j-2}b_i
 \sum_{\substack{l<j\\1/p_l-1/p_j=\gamma}} A_{il}w_l,\\
 P_*(w)&=P_1(w)-DF_0(w)R C_1w.
\end{align*}
At $b_i=0$ the derivative factor is interpreted as zero. Let $w_0(\xi)$ be the unique limiting minimizer from Theorem~\ref{thm:graded}, and $E_1(\xi)=P_*(w_0(\xi))$.
\begin{theorem}[First variation and volume cancellation]\label{thm:cancel}
Uniformly on compact target sets,
\begin{equation}\label{eq:firstvar}
 t^{-1}E(L^{-1}D_t^X\xi)=E_0(\xi)+t^\gamma E_1(\xi)+O(t^{\gamma+\delta}).
\end{equation}
The scaled finite minimizing state differs from $w_0(\xi)$ by $O(t^{\gamma/m})$. With $V_0=\vol\{E_0\le1\}$, the improved volume estimate is
\begin{equation}\label{eq:cancel}
 \vol\{E\le t\}=|\det L|^{-1}t^\alpha\big[V_0+O(t^{\gamma+\delta})\big].
\end{equation}
The improvement over the first-order volume error does not require that $E_1$ vanish pointwise. It is asserted for the linear model, not for the critical nonlinear jets of Section~\ref{sec:curved}.
\end{theorem}
\begin{proof}
Use $\epsilon=t^\gamma$ and $R_t=R(C(t)R)^{-1}$. The linear change $M_t=I+R_t(C_0-C(t))$ is invertible for small $t$, and $C(t)M_t=C_0$. It maps the entire limiting affine fiber bijectively onto the finite one. Expanding its coefficients gives $M_t=I-\epsilon RC_1+O(t^{\min(2\gamma,g_2)})$. The functions $|b|^q$, $q>1$, have locally H\"older continuous first derivatives of exponent $\min(1,q-1)$. Applying the Taylor estimate on bounded state sets therefore yields
\[
 F_t(M_tw)=F_0(w)+\epsilon P_*(w)+O(t^{\gamma+\delta})
\]
uniformly there. The rate is valid since $\delta\le \gamma\theta/m$ and $\delta\le g_2-\gamma$. The pulled-back finite minimizers $\widetilde w_t$ are uniformly bounded on compact target sets by Theorem~\ref{thm:graded} and $M_t^{-1}=I+O(\epsilon)$.

On a fixed bounded box, the scalar Bregman difference of $|u|^q$ is bounded below by a positive constant times $|u-v|^{\max(2,q)}$. For $1<q\le2$ this follows by integrating the second derivative, bounded below on the box away from the integrable singularity at zero. For $q>2$, divide by $|u-v|^q$ in the integral of the second derivative along the segment; the resulting positive continuous function of $v/(u-v)$ has a strictly positive infimum, as it grows at infinity. Thus the selected coordinate terms of $F_0$, plus convexity of its other terms, give $F_0(w)-F_0(w_0)\ge c\|w-w_0\|^m$ on the fixed fiber: the first variation vanishes on $\ker C_0$. Uniform comparison of the finite and limiting objectives gives $F_0(\widetilde w_t)-F_0(w_0)=O(\epsilon)$, hence $\|\widetilde w_t-w_0\|=O(t^{\gamma/m})$. This also bounds the original scaled minimizing state since $M_t=I+O(\epsilon)$. As $P_*$ is locally $\theta$-H\"older, the difference $\epsilon(P_*(\widetilde w_t)-P_*(w_0))$ is $O(t^{\gamma+\gamma\theta/m})$. Upper testing at $w_0$ and lower testing at $\widetilde w_t$ now prove \eqref{eq:firstvar}.

For the volume, use the compact weighted sphere $\Sigma=\{E_0=1\}$. Define a finite measure $\nu$ on $\Sigma$ by pushing forward Lebesgue measure on $\{0<E_0\le1\}$ under $\xi\mapsto D^X_{1/E_0(\xi)}\xi$. Its mass is $V_0$. Homogeneity gives weighted radial integration $\alpha\rho^{\alpha-1}d\rho\,d\nu$, with $\xi=D_\rho^X\zeta$. This follows first for radial intervals and measurable angular sets by scaling and then for general nonnegative integrands. The blockwise minimizer scales as $w_0(D_\rho^X\zeta)=D_\rho^Z w_0(\zeta)$, so $E_1(D_\rho^X\zeta)=\rho^{1+\gamma} E_1(\zeta)$: every cross term uses a reciprocal-degree gap $\gamma$. By \eqref{eq:firstvar} and boundedness of scaled sublevels, their radial sections are sandwiched by the sets with $\rho\le1-\epsilon E_1(\zeta)\pm C t^{\gamma+\delta}$. Indeed on a fixed band around one the function $\rho+\epsilon\rho^{1+\gamma} E_1(\zeta)$ has derivative bounded away from zero, its boundary error is $O(\epsilon^2)$, and outside the band membership follows from the zeroth-order limit. This argument does not require monotonicity of the exact finite energy along weighted rays. Integration gives the scaled volume
\[
 V_0-\alpha\epsilon\int_\Sigma E_1\,d\nu+O(t^{\gamma+\delta}).
\]
The measure $\nu$ is invariant under each separate target-block sign flip, because $E_0$ is even separately in its blocks. The corresponding state block of $w_0$ flips sign (and a block with no target has minimizer zero). Every summand in $P_*$ pairs two different blocks: a derivative in block $j$ times a linear form in block $l<j$. This applies to the repair term because $R$ is block diagonal. Consequently averaging each summand over all independent sign flips gives zero. Hence $\int E_1\,d\nu=0$, proving \eqref{eq:cancel} with the target-coordinate Jacobian retained.
\end{proof}
\begin{example}[A nonzero second volume correction]
For the full target $(x,y)$ with cost $x^2+(y+x)^4+y^4$, take $\epsilon=t^{1/4}$ and scale $x=t^{1/2}X$, $y=t^{1/4}Y$. The normalized first variation is $4XY^3$, not identically zero. The shear $Z=Y+\epsilon X/2$ has determinant one and changes the normalized cost exactly to
\[
 X^2+2Z^4+3\epsilon^2 X^2 Z^2+\epsilon^4X^4/8.
\]
Here $\alpha=3/4$, $V_0=\vol\{X^2+2Z^4\le1\}$. The radial argument in the preceding proof (now with parameter $\epsilon^2$ and no fiber) gives
\[
 \vol\{\Phi\le t\}=t^{3/4}V_0[1-c\,t^{1/2}+O(t)],\qquad
 c=\frac{9}{4\sqrt2}\frac{\mathrm B(3/2,3/4)}{\mathrm B(1/2,1/4)}>0.
\]
Indeed under the normalized cone measure $(X^2,2Z^4)$ has the Dirichlet$(1/2,1/4)$ distribution on the unit simplex by the same power-density calculation used for the leading coefficient. The mean of $X^2 Z^2$ is $2^{-1/2}\mathrm B(3/2,3/4)/\mathrm B(1/2,1/4)$. Thus the leading pointwise coupling disappears from the volume, but a higher-order geometric correction can remain. This is not a claim that the general rate in \eqref{eq:cancel} is sharp.
\end{example}

\subsection{Second volume variation with an optimized quadratic fiber}\label{sec:secondvar}
We now restrict to two degrees, with an even integer $p\ge4$, a positive definite fast quadratic form $H$, and a full slow target. Let
\[
 \Phi(z,y)=\tfrac12z^THz+\sum_i c_i(A_i y+B_i z)^p,
 \qquad (a,b)=(Cz,y+Dz),
\]
where $C$ has row rank $k\ge1$, the $A_i$ span the $d$-dimensional slow row space ($d\ge1$), and $c_i>0$. Use $\gamma=1/2-1/p$, $\epsilon=t^\gamma$, $\alpha=k/2+d/p$. Upon scaling and eliminating the full slow target, the normalized quotient is exactly
\[
 G_\epsilon(a,b)=\min_{CZ=a}\left[\tfrac12Z^THZ+\sum_i c_i(A_i b+\epsilon M_iZ)^p\right],\qquad M_i=B_i-A_iD,
\]
where $a,b$ now denote normalized targets. Set
\begin{align*}
 Z_0&=H^{-1}C^T(CH^{-1}C^T)^{-1}a,\\
 G_0&=\tfrac12Z_0^THZ_0+\sum_i c_i(A_i b)^p,\\
 g&=\sum_i pc_i(A_i b)^{p-1}M_i^T,\\
 Q&=\sum_i \tfrac12p(p-1)c_i(A_i b)^{p-2}(M_iZ_0)^2.
\end{align*}
Let $N$ have columns forming a basis of $\ker C$, $H_N=N^THN$; kernel terms are interpreted as zero if $\ker C=0$. On $\Sigma=\{G_0=1\}$ let $\langle\cdot\rangle$ be the normalized weighted angular average from Theorem~\ref{thm:cancel}, with $V_0=\vol\{G_0\le1\}$.
\begin{theorem}[Quadratic-fiber second variation]\label{thm:secondvol}
Uniformly on compact target sets,
\[
 G_\epsilon=G_0+\epsilon G_1+\epsilon^2G_2+O(\epsilon^3),\quad
 G_1=g^TZ_0,\quad G_2=Q-\tfrac12(N^Tg)^TH_N^{-1}(N^Tg).
\]
The original target volume is
\begin{equation}\label{eq:secondvol}
 V(t)=t^\alpha V_0[1+D_2t^{2\gamma}+O(t^{4\gamma})],\qquad
 D_2=\alpha\left\langle\left(\gamma+\tfrac{\alpha+1}{2}\right)G_1^2-G_2\right\rangle.
\end{equation}
The coefficient need not have a universal sign.
\end{theorem}
\begin{proof}
Write $Z=Z_0+Nw$. Since $N^THZ_0=0$, the stationary equation at $\epsilon=0,w=0$ has $w$-Jacobian $H_N>0$. The analytic implicit function theorem gives $w=-\epsilon H_N^{-1}N^Tg+O(\epsilon^2)$, with common neighborhood and uniform Taylor bounds on compact target sets. Strict convexity in $Z$ ensures that this stationary solution is the global minimizing fiber state for real $\epsilon$. Substitution proves the value expansion. This use of a positive definite fiber Hessian is a special case of smooth optimization sensitivity, not a general second-order sensitivity theorem \cite{bonnans}.

For normalized sublevels, $Z$ is bounded by $H>0$ and then $b$ by the spanning $A_i$. The exact scaling identity $G_\epsilon(D_\rho^X\zeta)=\rho G_{\epsilon\rho^\gamma}(\zeta)$ makes $G_j$ of weighted degree $1+j\gamma$. On the compact angular sphere the radial boundary at $\epsilon=0$ is $\rho=1$, and its derivative in $\rho$ is one. Uniform convergence and boundedness exclude spurious outer components, and the analytic radial root describes the entire sublevel ray: inside a common band about one its derivative is positive, while outside the band the sign follows from the zeroth-order limit. Its expansion is
\[
 \rho=1-\epsilon G_1+\epsilon^2[(1+\gamma)G_1^2-G_2]+O(\epsilon^3).
\]
Integrate $\rho^\alpha$ against the angular measure. The normalized volume is analytic near zero (uniform analytic expansions on the compact sphere). The identity $G_{-\epsilon}(a,b)=G_\epsilon(-a,b)$, obtained by $Z\mapsto -Z$, makes it even. The first coefficient therefore vanishes and the remainder after second order is $O(\epsilon^4)$. Expanding $\rho^\alpha$ gives \eqref{eq:secondvol}. The computation concerns a projected sublevel volume and does not integrate the size of the eliminated fibers.
\end{proof}

\begin{example}[A sign-changing relaxation and a balanced fourth term]\label{ex:relax}
Take $\Phi_\eta=x^2+w^2+(y+x+\eta w)^4+y^4$ with target $(x,y)$ and internal variable $w$. Let $V_\eta(t)$ be its projected sublevel volume and retain $V_0=\vol\{X^2+2Y^4\le1\}$ as the limiting normalized reference (not the finite volume at $\eta=0$). Then
\begin{align}\label{eq:quartic-vol}
 V_\eta(t)&=t^{3/4}V_0\left[1+c(\eta^2-1)t^{1/2}+D_4(\eta)t+O(t^{3/2})\right],\notag\\
 D_4(\eta)&=-\frac{3(25\eta^4-10\eta^2-7)}{112},\qquad
 c=\frac9{4\sqrt2}\frac{\mathrm B(3/2,3/4)}{\mathrm B(1/2,1/4)}.
\end{align}
The remainder is uniform for $\eta$ in compact sets. In particular the second-order term changes sign at $|\eta|=1$, where $D_4=-3/14$.

For details, use $\epsilon=t^{1/4}$ and the determinant-one shear $Z=Y+\epsilon X/2$. The normalized energy becomes
\[
 X^2+(Z-\epsilon X/2)^4+J_{\epsilon\eta}(Z+\epsilon X/2),\qquad
 J_a(s)=\min_W[W^2+(s+aW)^4].
\]
The unique residual $q=s+aW$ solves $q+2a^2q^3=s$, and $J_a(s)=q^4+4a^2q^6$. Inverting this scalar equation gives $q=s-2a^2s^3+12a^4s^5+O(a^6)$ and hence $J_a(s)=s^4-4a^2s^6+24a^4s^8+O(a^6)$ on compact sets. The sheared energy is therefore $X^2+2Z^4+\epsilon^2 A+\epsilon^3 B+\epsilon^4 C_4+O(\epsilon^5)$ with
\begin{align*}
 A&=3X^2 Z^2-4\eta^2Z^6,\quad B=-12\eta^2XZ^5,\\
 C_4&=24\eta^4Z^8-15\eta^2X^2Z^4+X^4/8.
\end{align*}
The radial expansion through fourth order gives the volume coefficients
\[
 -\alpha\langle A\rangle,\qquad
 \alpha\left\langle\left(2\gamma+\frac{\alpha+1}{2}\right)A^2-C_4\right\rangle,
\]
with $\alpha=3/4$, $\gamma=1/4$. For $S_1=X^2$, $R_1=2Z^4$ the angular law is Dirichlet$(1/2,1/4)$; its moments are $(1/2)_i(1/4)_j/(3/4)_{i+j}$. In particular $\langle Z^6\rangle=(3/4)\langle X^2Z^2\rangle$, $A^2=R_1(3S_1-2\eta^2R_1)^2/2$ and $C_4=6\eta^4R_1^2-(15/2)\eta^2S_1R_1+S_1^2/8$. The beta moments give \eqref{eq:quartic-vol}. The analytic expansion is uniform also in compact $\eta$-intervals by the same positive Hessian and compact radial argument. Volume parity removes odd powers through degree five, giving the stated sixth-order remainder.
\end{example}

\begin{theorem}[Unique finite-tolerance volume threshold]\label{thm:threshold}
In Example~\ref{ex:relax}, for each $t>0$ there is a unique $\eta_c(t)>0$ such that $V_{\eta_c(t)}(t)=V_0t^{3/4}$. The ratio to this reference is smaller for $|\eta|<\eta_c(t)$ and larger for $|\eta|>\eta_c(t)$. The threshold is continuous for $t>0$ and satisfies
\begin{align}
 \eta_c(t)&=1+\frac{3}{28c}t^{1/2}+O(t) &&(t\downarrow0),\label{eq:smallthreshold}\\
 \eta_c(t)&=\sqrt{1+\sqrt2}+O(t^{-1/4}) &&(t\to\infty).\label{eq:largethreshold}
\end{align}
No monotonicity of $\eta_c$ as a function of $t$ is asserted.
\end{theorem}
\begin{proof}
The value is $x^2+y^4+J_\eta(x+y)$. It is even in $\eta$. For $0<\eta_1<\eta_2$ and $s\ne0$, the minimizer $W_1$ for $J_{\eta_1}(s)$ is nonzero, since the derivative at zero is $4\eta_1s^3\ne0$. Testing $W_2=(\eta_1/\eta_2)W_1$ strictly decreases the squared internal cost while preserving the quartic residual. For $\eta_1=0$ strict improvement follows from the nonzero derivative at zero for $\eta_2$. Thus the value decreases strictly at every $x+y\ne0$. Each positive level has a boundary point with $x=0,y>0$ (the value along this ray is continuous and strictly increasing by the monotonicity of $J_\eta$ in $|s|$, also evident from its scalar root formula). At that point the larger-$\eta$ value is strictly below the level; continuity gives an open region newly included. All target sublevels are compact, since the value is at least $x^2+y^4$, and their positive levels have zero area: the value is strictly convex and zero at the origin, so every ray has at most one positive level point. This proves strict volume monotonicity and joint continuity in $t>0,\eta$ by dominated convergence on locally bounded boxes.

At $\eta=0$ the exact normalized shear gives $X^2+2Z^4+3\epsilon^2 X^2Z^2+\epsilon^4X^4/8$, so its volume is strictly smaller than the reference for all $t>0$. As $\eta\to\infty$, testing $w=-(x+y)/\eta$ gives pointwise convergence to $x^2+y^4$, and the limiting ratio is $2^{1/4}>1$. Existence, uniqueness and continuity of the threshold now follow from strict monotonicity and continuity. By \eqref{eq:quartic-vol}, fixed $\eta$ just below and above one bracket the small-$t$ root. Write $\tau=t^{1/2}$. The analytic, even-$\epsilon$ expansion gives an analytic normalized excess divided by $\tau$ near $(\eta,\tau)=(1,0)$, with $\eta$ derivative $2c>0$ and $\tau$ derivative $-3/14$. The implicit function theorem proves \eqref{eq:smallthreshold}.

For large $t$ set $m=t^{1/4}$. In normalized targets the exact value is
\[
 X^2+Y^4+\min_W[W^2+(Y+m(X+\eta W))^4].
\]
On compact $(X,Y)$ sets and compact positive $\eta$ intervals, testing $W=-(X+Y/m)/\eta$ bounds the minimizing $W$ and the residual uniformly. Hence $W=-X/\eta+O(m^{-1})$, and the normalized value differs by $O(m^{-1})$ from $(1+\eta^{-2})X^2+Y^4$. A uniform sublevel sandwich applies on the common compact unit box, giving
\[
 \frac{V_\eta(t)}{V_0t^{3/4}}=\frac{2^{1/4}}{\sqrt{1+\eta^{-2}}}+O(t^{-1/4}).
\]
The limiting ratio is strictly increasing with positive derivative near its unique unit crossing $\sqrt{1+\sqrt2}$. Bracket the threshold there by fixed nearby values, then apply the uniform error and mean-value bound to get \eqref{eq:largethreshold}.
\end{proof}

\section{Weighted analytic costs and curved target fibers}\label{sec:curved}
Let $\Phi(z)=\sum_i c_i|f_i(z)|^{q_i}$, with real analytic rows $f_i$ and target map $G$ near zero, all vanishing there. Assume the gradients of the energy rows span the entire state space and $DG(0)$ has rank $k$. Use the adapted coordinates of Section~\ref{sec:graded} for the linearizations of these maps; write the target in those coordinates as $H(u)=LG(z(u))$. Each component of block $j$ has assigned weight $1/p_j$; the weight of a monomial is the sum of its variable weights $1/p_l$ with multiplicities. Suppose all monomials in $f_i$ of degree assignment $p_j$ and in each component of $H_j$ have weight at least $1/p_j$. Retain terms of exactly the assigned weight in $f_i^0,H_j^0$. The leading terms have the form
\begin{equation}\label{eq:tri}
f_i^0(w)=A_{ij}w_j+P_i(w_{>j}),\qquad H_j^0(w)=C_{jj}w_j+Q_j(w_{>j}).
\end{equation}
Here $P_i,Q_j$ are polynomials of higher-block variables: a nonlinear monomial at the assigned weight cannot contain a variable of that weight or greater. For $\gamma>0$ no greater than the smallest positive excess weight among nonleading terms, the scaled maps converge in $C^1$ on compact sets at rate $O(t^\gamma)$. If no such terms exist, the scaled maps are exact. For analytic series the positive gap exists even for irrational weights: only finitely many monomials have weight below any fixed bound. Truncating at ordinary degree $N$ so that $(N+1)\min_j1/p_j$ exceeds the largest assigned weight plus $\gamma$ proves the claimed remainder, including scaled derivatives.

\begin{theorem}[Curved quotient and local volume]\label{thm:curved}
Restrict the finite cost minimization to a sufficiently small fixed closed neighborhood of zero in the adapted state chart, with zero in its interior. Set the value to $+\infty$ at unattainable targets. Define
\[
 F_0(w)=\sum_i c_i|f_i^0(w)|^{q_i},\qquad E_0(\xi)=\min_{H^0(w)=\xi}F_0(w).
\]
Then $E_0$ is finite, continuous, coercive, positive off zero, and $E_0(D_c^X\xi)=cE_0(\xi)$. With $\alpha=\sum_j d_j/p_j$, uniformly on compact target sets,
\begin{align}
 t^{-1}E(L^{-1}D_t^X\xi)&=E_0(\xi)+O(t^\gamma),\\
 \vol\{E\le t\}&=|\det L|^{-1}t^\alpha\big(\vol\{E_0\le1\}+O(t^\gamma)\big).\label{eq:curvedvol}
\end{align}
Every cluster point of scaled minimizers for $t\downarrow0$, $\xi\to\xi_0$ is a limiting minimizer at $\xi_0$. If limiting minimizers are unique throughout a compact target set, convergence to that map is uniform there. With strict excess for every nonlinear term the block separation of Theorem~\ref{thm:graded} holds in the limit; critical terms must instead be retained.
\end{theorem}
\begin{proof}
The selected leading energy rows combine into a triangular polynomial automorphism: each block is $w_j$ plus a polynomial in higher blocks. Backward solution proves bijectivity and gives a polynomial inverse. Therefore $F_0$ is coercive with sole zero at the origin. By the full row ranks of $C_{jj}$, $H^0$ is onto and a submersion everywhere; solving blocks backwards with fixed linear right inverses gives bounded feasible states on compact target sets. Homogeneity follows from the weighted dilation in \eqref{eq:tri}.

Define $R(u)=\max_{j,a}|u_{j,a}|^{p_j}$. On the compact shell $R(w)=1$ the cost $F_0$ has a positive minimum. Scaling by $R(u)$ and applying the compact Taylor bound proves $cR(u)\le\Phi(u)\le CR(u)$ near zero. This gives uniform scaled-state boundedness for finite minima once a trial of order $t$ is constructed.

Here feasible correction must be justified for nonlinear maps. Choose a fixed injection $J$ into state coordinates by selecting $d_j$ pivot columns of each $C_{jj}$. Then $DH^0(w)J$ is triangular with constant invertible diagonal; on any bounded box its inverse is uniformly bounded. The same is true for $DH_t(w)J$, where $H_t=(D_t^X)^{-1}H(D_t^Z w)$, for small $t$. For either map $H_*$, a point $w$ with small residual $r_0=\xi-H_*(w)$ is corrected by $Jv$: the map
\[
 v\longmapsto v+(DH_*(w)J)^{-1}(\xi-H_*(w+Jv))
\]
is a contraction on the ball of radius $2\|(DH_*(w)J)^{-1}r_0\|$ for sufficiently small residual, uniformly on the box. Indeed its derivative norm is at most $1/2$ on a fixed small ball, using uniform continuity of $DH^0$ and $C^1$ closeness. This proves exact feasibility with correction $O(\|r_0\|)$. Applied first to $H^0$, the same argument establishes continuity of $E_0$ by upper testing and lower compactness; coercivity of $E_0$ follows since bounded $F_0$ bounds $H^0$.

A limiting minimizer can be corrected to $H_t=\xi$ with error $O(t^\gamma)$, giving an unscaled trial of order $t$. This lies inside the local chart for small $t$. All minimizing states at finite scale are then bounded after scaling by the shell bound. Correct them back to $H^0=\xi$. Both normalized costs are uniformly Lipschitz on the common enlarged box and differ by $O(t^\gamma)$ there (since $q_i>1$). The two tests prove the uniform value rate. Compactness and continuity give the cluster-point and uniqueness claims. Finally the scaled sublevels are bounded by the shell estimate and bounded scaled target maps. Anisotropic homogeneity gives the same sublevel sandwich as in Theorem~\ref{thm:graded}, proving \eqref{eq:curvedvol}. Strict excess removes $P_i,Q_j$ in \eqref{eq:tri}.\end{proof}
\begin{example}[Critical and subcritical terms]
For $\Phi=x^2/2+(x-y^k)^2/2+y^q/q$ ($q$ even, $k\ge2$) and target $y=a$, square completion gives $E(a)=a^{2k}/4+a^q/q$. The effective degree is $\min(2k,q)$; a critical term $2k=q$ changes the coefficient. A subcritical term $2k<q$ changes the degree. For a curved target instead let $\Phi=x^2/2+y^q/q$ and $a=x-y^k$ with even $k$. The quotient is $\min_{v\ge0}[(a+v)^2/2+v^{q/k}/q]$. For $a\ge0$ the value is $a^2/2$. At $q=2k$ and $a<0$ the value is $a^2/[2(k+1)]$, with two distinct states $y=\pm(-ka/(k+1))^{1/k}$. If $q>2k$, the negative-side value is asymptotic to $|a|^{q/k}/q$: the trial $v=|a|$ bounds the value, and the quadratic term forces $v=|a|+o(|a|)$ for any minimizer. Thus the linearized target may have an incorrect degree, and critical compatibility does not guarantee uniqueness. These are counterexamples to unrestricted nonlinear extensions, not to Theorem~\ref{thm:curved}.
\end{example}

\section{Exact elimination of a quadratic internal block}\label{sec:elim}
Consider $\Phi(z,y)=\frac12(Az-P(y))^TW(Az-P(y))+U(y)$, where $A$ has full column rank, $W$ is SPD, $P,H$ are polynomial maps vanishing at zero, $U$ is a continuous nonnegative slow cost, all slow coordinates $y$ are targets, and optional fast targets are $a=L_f z+H(y)$ with $L_f$ of full row rank $\ell$. Define
\[
 G_f=A^TWA,\quad z_0=G_f^{-1}A^TWP,\quad R=P-Az_0,\quad S=L_fG_f^{-1}L_f^T,\quad b=a-H-L_fz_0.
\]
\begin{theorem}[Elimination and lifting]\label{thm:elim}
The minimized value is
\begin{equation}\label{eq:elim}
 E(a,y)=U(y)+\tfrac12R^TWR+\tfrac12 b^TS^{-1}b,
 \qquad z_*=z_0+G_f^{-1}L_f^TS^{-1}b.
\end{equation}
Omit the final terms when $\ell=0$. Put $E_s=U+R^TWR/2$, $h=\ell/2$, $J_S=(2\pi)^h\sqrt{\det S}/\Gamma(1+h)$ (or $1$ for no extra targets). For unrestricted $a$ the full target volume is exactly (for $h=0$, interpret the integrand as the indicator of $E_s(y)\le t$)
\begin{equation}\label{eq:section}
 V_{\rm full}(t)=J_S\int (t-E_s(y))_+^h\,dy.
\end{equation}
If $V_s(t)\sim C t^\lambda(\log(1/t))^d$ with $\lambda>0$, $d\ge0$, and fixed $h$, then
\[
V_{\rm full}(t)\sim J_SC\frac{\Gamma(1+h)\Gamma(1+\lambda)}{\Gamma(1+h+\lambda)}t^{h+\lambda}(\log(1/t))^d.
\]
\end{theorem}
\begin{proof}
$A^TWR=0$ gives the square completion. The claimed correction satisfies the target equation and is $G_f$-orthogonal to $\ker L_f$, proving optimality. The shear $a\mapsto b$ has Jacobian one; each section is an ellipsoid of the displayed volume. For $h>0$ positive layer integration gives $V_{\rm full}=J_Sh\int_0^t(t-s)^{h-1}V_s(s)\,ds$. Divide by the stated power-log order and substitute $s=tw$. For small $t$, the normalized $V_s(tw)$ is dominated by a constant times $w^\lambda(1+|\log w|)^d$, integrable against $(1-w)^{h-1}dw$. Dominated convergence gives the beta factor. For $h=0$ the section means an indicator and the statement is immediate.\end{proof}

The explicit family below can be realized after such an elimination: for $Q_e(u,v)=u^2-(2-e)uv+v^2$, minimize $z^2/2+(z-2Q_e)^2/2+u^{2r}+v^{2r}$ over $z$, targeting $(u,v)$. The residual is exactly $Q_e^2$ in the minimized cost. Add an independent quadratic state with a shifted unrestricted target to obtain \eqref{eq:section}. This connects the following crossover to constrained optimization; it does not require every residual to be quadratic or all nonlinearly constrained problems to admit elimination.

\section{A uniform two-sided sublevel crossover}\label{sec:cross}
Fix an integer $r\ge3$. Define
\begin{align*}
 E_e(u,v)&=Q_e(u,v)^2+u^{2r}+v^{2r},& V(t,e)&=\vol\{E_e\le t\},\\
 a&=\tfrac12-\tfrac1r,&\lambda_0&=\tfrac14+\tfrac1{2r},\\
 A_e&=1-e/4,& \kappa&=e/t^a,\\
 F_\kappa(X,Y)&=(Y^2+\kappa X^2)^2+2X^{2r},& C_r(\kappa)&=\vol\{F_\kappa\le1\}.
\end{align*}
Here $e=2-\beta$. The notation $A_e$ is scalar and distinct from the earlier energy matrix $A$. All constants indexed by $r$ can depend on fixed $r$. Assume $0<t\le1$, $|e|\le1/4$. Put $B_r=2^{2r}$ and $\sigma=|e|+t^a$.
\begin{theorem}[Moving-parameter area]\label{thm:cross}
If $B_r\sigma<1$, then
\begin{equation}\label{eq:sandwich}
 \sqrt{1-B_r\sigma}\,C_r(\kappa)\le \sqrt{A_e}\,t^{-\lambda_0}V(t,e)\le C_r(\kappa).
\end{equation}
The upper bound holds throughout the stated parameter range. In particular the relative approximation is uniform even for unbounded $\kappa$ along joint paths $e,t\to0$.
\end{theorem}
\begin{proof}
Let $x=(u+v)/2,y=u-v$, an absolute-Jacobian-one transformation. Then $Q_e=e x^2+A_e y^2$. Scale $x=t^{1/(2r)}X$, $y=t^{1/4}Y/\sqrt{A_e}$ and put $D=t^{a/2}Y/(2\sqrt{A_e})$. The normalized energy is exactly $F_\kappa+\Delta$, where
\begin{equation}\label{eq:delta}
 \Delta=2\sum_{j=1}^r\binom{2r}{2j}X^{2r-2j}D^{2j}\ge0.
\end{equation}
On $F_\kappa\le1$, $|X|\le1$, $Y^2\le1+|\kappa|X^2$ and $D^2\le\sigma/3$. Thus $\Delta\le B_r\sigma$ for $\sigma<1$. The normalized sublevel is between $\{F_\kappa\le1-B_r\sigma\}$ and the unit sublevel. Ordinary dilation by $(1-B_r\sigma)^{1/4}$ sends the unit sublevel into the former set since the nonnegative terms have degrees 4 and $2r$. The area factor is its square. This gives \eqref{eq:sandwich}, using the exact Jacobian.\end{proof}

Set $R_*=2^{-1/(2r)}$ and $g(X)=\sqrt{1-2X^{2r}}$ for $0\le X\le R_*$. Exact section integration yields
\begin{equation}\label{eq:profile}
 C_r(\kappa)=4\int_0^{R_*}\left[\sqrt{(g(X)-\kappa X^2)_+}-\sqrt{(-g(X)-\kappa X^2)_+}\right]dX.
\end{equation}
The profile is positive, finite and continuous, the latter by boundedness on compact parameter sets and nullity of a nonconstant polynomial level set. At zero $C_r(0)=\frac{4R_*}{2r}\mathrm B(1/(2r),5/4)$.
\begin{theorem}[Sharp signed profile tails]\label{thm:tails}
As $K\to+\infty$,
\begin{align}
 \sqrt K C_r(K)&=\pi-\pi m_r K^{-r}+O_r(K^{-2r}),\\
 \sqrt K C_r(-K)&=2\log K+c_r-d_r K^{-2}+O_r(\varepsilon_r(K)),\label{eq:neg}
\end{align}
where
\[
 m_r=4^{-r}\binom{2r}{r},\quad c_r=2+4\log2+(2\log2-4)/r,\quad
 d_r=\tfrac3{16}2^{2/r}\mathrm B(1-2/r,3/2)>0,
\]
 and $\varepsilon_3=K^{-3}$, $\varepsilon_4=K^{-4}\log K$, $\varepsilon_r=K^{-4}$ for $r\ge5$.
\end{theorem}
\begin{proof}
For positive $K$, set $Z=\sqrt K X$ and use polar coordinates $(Z,Y)$. The squared radial boundary $U$ solves $U^2+2K^{-r}\cos^{2r}\theta\,U^r=1$. Its derivative in $U$ is uniformly bounded away from zero near $K^{-r}=0$. Taylor expansion gives $U=1-K^{-r}\cos^{2r}\theta+O_r(K^{-2r})$ uniformly. Area is half the angular integral of $U$; the binomial expansion of the cosine gives its constant Fourier coefficient $m_r$.

For negative $K$ set $z=\sqrt K X$, $L_*=R_*\sqrt K$ and $H(z)=g(z/\sqrt K)$. Define $D(z,H)=\sqrt{z^2+H}-\sqrt{(z^2-H)_+}$. For $L_*>1$ a direct primitive gives
\begin{align*}
 I(L_*)&=\int_0^{L_*}D(z,1)\,dz\\
 &=\tfrac12\{L_*(\sqrt{L_*^2+1}-\sqrt{L_*^2-1})+\operatorname{arsinh} L_*+\operatorname{arcosh} L_*\}\\
 &=\log(2L_*)+\tfrac12-\tfrac1{32 L_*^4}+O(L_*^{-8}).
\end{align*}
For $z\ge2$, the even binomial series of $(1\pm H/z^2)^{-1/2}$ gives
\[
 \partial_H D(z,H)=z^{-1}+3H^2/(8z^5)+R(z,H),\qquad 0\le R(z,H)\le(16/15)z^{-9},
\]
uniform for $0\le H\le1$. Thus the difference from the reference is $(H-1)/z+(H^3-1)/(8z^5)$ plus an error bounded by $(16/15)(1-H)z^{-9}$. Since $1-H\le2z^{2r}K^{-r}$, integrating the last term from $2$ to $L_*$ gives $O_r(\varepsilon_r(K))$. On $[0,2]$, $H=1+O_r(K^{-r})$. The first root is Lipschitz there with respect to $H$ near one. For the second root the difference is bounded by $\sqrt{(z^2-1+\delta)_+}-\sqrt{(z^2-1)_+}$ with $\delta=O_r(K^{-r})$. Its integral is $O(\delta)$: above one use $\delta/\sqrt{z-1}$, and below one the support length is $O(\delta)$ with height $\sqrt\delta$. Extending the two leading comparison integrals to zero costs $O_r(K^{-r})$, since $2r>4$. Therefore \eqref{eq:profile} yields
\[
 \tfrac14\sqrt K C_r(-K)=I(L_*)+\int_0^{R_*}\frac{g-1}{X}\,dX
 +\frac1{8K^2}\int_0^{R_*}\frac{g^3-1}{X^5}\,dX+O_r(\varepsilon_r(K)).
\]
Substitution $s=2X^{2r}$ gives the first integral $(\log2-1)/r$. Integration by parts gives the second as $1/(4R_*^4)-(3r/2)\int_0^{R_*}X^{2r-5}g(X)dX$; the endpoint at zero vanishes. The boundary term cancels the inverse-fourth term of $I(L_*)$. The remaining beta integral is exactly $-d_r$ after including the factors in the area. This proves \eqref{eq:neg} with the stated remainder.\end{proof}

\begin{corollary}[Approach-path orders]\label{cor:path}
For $e=\pm c t^b$, $c,b>0$, the area equivalents are
\[
\begin{array}{c|cc}
 &e=+ct^b&e=-ct^b\\\hline
 b<a& (\pi/\sqrt c)t^{1/2-b/2}&(2(a-b)/\sqrt c)t^{1/2-b/2}\log(1/t)\\
 b=a&t^{\lambda_0}C_r(c)&t^{\lambda_0}C_r(-c)\\
 b>a&t^{\lambda_0}C_r(0)&t^{\lambda_0}C_r(0).
\end{array}
\]
\end{corollary}
\begin{proof}Combine \eqref{eq:sandwich}, continuity and Theorem~\ref{thm:tails}, noting $\lambda_0+a/2=1/2$.\end{proof}
These joint-path results do not infer fixed nonzero $e$ asymptotics from a vanishing-error sandwich. For the sharper tail coefficients in the original model the extra absolute errors in the normalized positive and negative tails are $O_r(\sigma)$ and $O_r(\sigma\log K)$, respectively. Sufficient conditions for the displayed power corrections to transfer are $\sigma K^r\to0$ and $\sigma K^2\log K\to0$, respectively. They are not necessary conditions.

\section{Quadratic target lifts and an effective tolerance}\label{sec:lift}
Add unrestricted quadratic targets as in \eqref{eq:section}, with slow energy $E_e$ and any shift of the quadratic section. Write $h=\ell/2$ and
\[
 P_h(\kappa)=\int_{\R^2}(1-F_\kappa)_+^h\,dX\,dY,
\]
where $h=0$ denotes the indicator integral. Integral identities also apply to real $h>0$; geometric interpretation requires integer $\ell$. Let $V_{\rm full}(t,e)$ be the exact target volume. Positive layer integration and anisotropic scaling give
\begin{equation}\label{eq:layer}
 P_h(\kappa)=h\int_0^1(1-w)^{h-1}U_\kappa(w)\,dw,\quad U_\kappa(w)=w^{\lambda_0}C_r(\kappa w^{-a}),\quad h>0.
\end{equation}
The moving parameter $\kappa w^{-a}$ must be retained in each layer.
\begin{theorem}[Dimension-independent effective-budget bound]\label{thm:eff}
With $M_h(s)=\Gamma(3/2+s)\Gamma(h+3/2)/(\Gamma(3/2)\Gamma(h+3/2+s))$ and $M_0(s)=1$, let
\[
 \mathcal R=\frac{\sqrt{A_e}V_{\rm full}(t,e)}{J_S t^{\lambda_0+h}P_h(\kappa)}.
\]
Then for all $h\ge0$,
\begin{equation}\label{eq:eff}
 0\le1-\mathcal R\le\min\{1,B_r(|e|+t^a M_h(a))\},\qquad
 M_h(a)\le\left(\frac{3/2}{h+3/2}\right)^a.
\end{equation}
In particular the relative error is $O_r(|e|+(t/(1+h))^a)$, uniformly in the number of targets, $\kappa$, the shift and $S$ after retaining $J_S$ exactly.
\end{theorem}
\begin{proof}
For $0<u\le v$, ordinary dilation and the nonnegative homogeneous degrees 4 and $2r$ give
\[
 (u/v)^{1/2}\le U_\kappa(u)/U_\kappa(v)\le(u/v)^{1/r}.
\]
Indeed scaling down by $(u/v)^{1/4}$ maps the larger sublevel into the smaller, and scaling the smaller up by $(v/u)^{1/(2r)}$ maps it into the larger. Thus the probability density proportional to $(1-w)^{h-1}U_\kappa(w)$ on $(0,1)$ lies in stochastic order between $\operatorname{Beta}(1+1/r,h)$ and $\operatorname{Beta}(3/2,h)$. To verify the order, compare density ratios: they are increasing relative to the former and decreasing relative to the latter. For an increasing test function its covariance with the ratio has the corresponding sign, by integrating the product of differences over two independent samples of the comparison distribution. This proves the order without assuming convexity of $F_\kappa$.

At level $tw$ Theorem~\ref{thm:cross} bounds the nonnegative relative deficit by $\min(1,B_r(|e|+(tw)^a))$; use the trivial lower bound zero when the square-root estimate does not apply. Integrate against the normalized layer density. Its expectation of $w^a$ is at most the moment $M_h(a)$ of the upper beta law. Jensen's inequality gives the second bound. The case $h=0$ is the area estimate itself. This proves \eqref{eq:eff}.\end{proof}
\begin{corollary}[Lifted profile tails]
Let $B_h=\Gamma(1+h)\Gamma(3/2)/\Gamma(h+3/2)$ and let $W$ have the $\operatorname{Beta}(3/2,h)$ law (for $h=0$, take $W=1$). Put $L_h=\mathbb E[-\log W]$. Then
\[
 \frac{\sqrt K P_h(\pm K)}{B_h}=\mathbb E[\sqrt{KW^{-a}}\,C_r(\pm KW^{-a})].
\]
For fixed $h$, the positive and negative expansions are respectively
\begin{align*}
 \pi-\pi m_r M_h(ar)K^{-r}+O_r(K^{-2r}M_h(2ar)),\\
 2\log K+c_r+2aL_h-d_r M_h(2a)K^{-2}+o(K^{-2}).
\end{align*}
The absolute negative remainder is bounded by the expectation of $O_r(\varepsilon_r(KW^{-a}))$, uniformly in $h$; a relative remainder with respect to the correction term must be checked separately if $h$ varies.
\end{corollary}
\begin{proof}The identity follows from \eqref{eq:layer} and $\lambda_0+a/2=1/2$. Inserting Theorem~\ref{thm:tails} is justified by its fixed-$r$ remainder estimates at arguments at least $K$, then beta integration. For $r=4$ the additional factor $\log(KW^{-a})$ is integrable and $W^{4a}|\log W|$ is bounded.\end{proof}

\section{A joint many-target expansion}\label{sec:many}
Retain the assumptions $r\ge3$ integer, $0<t\le1$, $|e|\le1/4$ from Section~\ref{sec:cross}. Take $h\ge1$, $\epsilon=t/h$, $\tau=\epsilon^a$, $\eta=e/\tau$, and $\sigma_*=|e|+\tau\le1$. Keep $A_e$ exactly. Rescaling the original slow cost at $\epsilon$ and integrating the quadratic targets gives the exact equality
\begin{equation}\label{eq:original}
 I=\frac{\sqrt{A_e}h^{\lambda_0}V_{\rm full}(t,e)}{J_S t^{\lambda_0+h}}
   =\int (1-G/h)_+^h\,dX\,dY,
\end{equation}
where $G=F_\eta+\Delta$ and \eqref{eq:delta} holds with $D=\sqrt\tau Y/(2\sqrt{A_e})$. Define the first correction and three integrals by
\begin{align*}
 \Delta_1&=\frac{r(2r-1)}{2A_e}\tau X^{2r-2}Y^2,\\
 Z&=\int e^{-F_\eta},&T&=\int F_\eta^2e^{-F_\eta},&U&=\int\Delta_1e^{-F_\eta},
\end{align*}
where all integrals are over $\R^2$.
\begin{theorem}[Two separate corrections]\label{thm:joint}
Uniformly in the real parameter $\eta$, even when it diverges, the normalized volume satisfies
\begin{equation}\label{eq:joint}
 I= Z-U-\frac{T}{2h}+O_r\big(Z(\sigma_*^2+\sigma_*/h+h^{-2})\big).
\end{equation}
The analogous limiting-profile identity is
\begin{equation}\label{eq:laplace}
 h^{\lambda_0}P_h(\eta h^{-a})=Z-\frac{T}{2h}+O(h^{-2}Z),
\end{equation}
where the latter constant may be chosen independently of $r\ge3$ and $\eta$. The critical scale for the many-target family is $e$ of order $(t/h)^a$.
\end{theorem}
\begin{proof}
For $q\ge0$, $h\ge1$, the pointwise estimate
\begin{equation}\label{eq:kernel}
 \left|(1-q/h)_+^h-e^{-q}(1-q^2/(2h))\right|\le h^{-2}e^{-q}(9q^3+q^4/8)
\end{equation}
follows by splitting at $q=h/2$. Below this split, the logarithm series has remainder between zero and $(2/3)q^3/h^2$ after $q+q^2/(2h)$; apply $|e^{-u}-1+u|\le u^2/2$ for $u\ge0$. Above it the error is at most $e^{-q}(1+q^2/(2h))\le9e^{-q}q^3/h^2$.

For $s=F_\eta$, ordinary dilation shows $\int e^{-s/2}\le\sqrt2\,Z$. Hence for every fixed nonnegative polynomial $p$ in $s$, $\int p(s)e^{-s}\le C(p) Z$ uniformly in $\eta$; bound $p(s)e^{-s/2}$ by its supremum. Integrability follows from bounded sublevels and polynomial sublevel growth under the same dilation. The normalized profile in \eqref{eq:laplace} is exactly $\int(1-F_\eta/h)_+^h$ by anisotropic scaling. Apply \eqref{eq:kernel} and the moment bound to prove \eqref{eq:laplace}.

For the original energy, $|X|^{2r}\le s/2$, $Y^2\le\sqrt{s}+|\eta|X^2$, and $A_e\ge15/16$. Thus $D^2\le\sigma_*(1+s)$ and $|X|^{2r-2j}\le1+s$ for $1\le j\le r$. The nonnegative terms in \eqref{eq:delta} give
\[
 0\le\Delta\le B_r\sigma_*(1+s)^{r+1},\qquad
 0\le\Delta-\Delta_1\le B_r\sigma_*^2(1+s)^{r+1}.
\]
Using the exponential Taylor bound and the uniform moments now gives $\int e^{-G}=Z-U+O_r(\sigma_*^2Z)$. Also for $d\ge0$, $|(s+d)^2e^{-d}-s^2|\le s^2d+2sd+d^2$, so $\int G^2 e^{-G}=T+O_r(\sigma_* Z)$. The function $G$ is a sum of a nonnegative degree-four term and the nonnegative degree-$2r$ terms $(X+D)^{2r}+(X-D)^{2r}$; its dilation yields the same moment estimate relative to $\int e^{-G}\le Z$. Apply \eqref{eq:kernel} with $q=G$ and combine these comparisons. This proves \eqref{eq:joint} without an expansion that is nonuniform in $\eta$.\end{proof}

At $e=0$ the profile is separable, $F_0=Y^4+2X^{2r}$. Scaling its exponential integral by a factor in the energy gives $T/Z=\lambda_0(\lambda_0+1)$. The elementary gamma integrals for $X^{2r-2},Y^2$ give
\[
 U/Z=\tau L_r,\qquad
 L_r=\frac{r(2r-1)}2\,2^{-(1-1/r)}
 \frac{\Gamma(1-1/(2r))}{\Gamma(1/(2r))}\frac{\Gamma(3/4)}{\Gamma(1/4)}>0.
\]
For $r=4$ this specializes to
\begin{equation}\label{eq:r4}
 I/Z=1-L_4(t/h)^{1/4}-\frac{33}{128h}
       +O\big(((t/h)^{1/4}+h^{-1})^2\big).
\end{equation}
The two corrections describe distinct mechanisms: the retained original polynomial energy and the finite number of quadratic targets. At bounded $\eta$, $h\tau\to0$ suffices to identify the first $1/h$ correction without subtracting $U$. On balanced paths $\tau\asymp h^{-1}$ both contributions must be retained. No necessity or universal lower bound for the corrections at unbounded $\eta$ is asserted. The normalization includes the exact dimension-dependent factor $J_S$; the statement does not compare raw volumes in different dimensions.

\section{Limitations, proof status and reproducibility}
The main chain consists of mixed-degree row filtrations, weighted-compatible local analytic quotients, exact quadratic elimination, and explicit uniform crossovers for one residual family. The nonlinear theorem is a sufficient-condition result; the counterexamples show why it cannot be applied indiscriminately. The moving-parameter result has a specified polynomial energy, not general analytic deformation. The dimension-independent bounds require unrestricted quadratic target sections, not arbitrary nonlinear observation costs. The scalar contact-order regularization theory and general Newton/Puiseux order computations developed in the internal research are not asserted as new core results in this draft. In particular, power-log asymptotics and resolution methods are established subjects \cite{lin,phong,greenblatt}. The homogeneous theory of \cite{le} is a close adjacent precedent. Its relation to the mixed-degree rank filtration requires further comparison; no priority is claimed here.

This manuscript is an internal synthesis of E32--E35 and E40--E43, with the exact fixed-dimensional lift formula from E39 and the linear first-variation refinement in E45. The latter does not extend the volume cancellation to critical nonlinear jets. E46--E47 add a smooth quadratic-fiber second variation and a finite-tolerance sign threshold for one quartic family. General degenerate-fiber second variations and monotonicity of the threshold in tolerance are not proved. The proofs of the selected statements are given above. The accompanying archive records source pins, a freshly reproduced E47 finite audit (including finite area enclosures for the quartic family), and a separate E48 source and algebraic consistency review. Such checks support implementation and algebraic consistency; they do not certify the continuum theorems, replace independent human review, or validate a physical model. The higher-order coefficients follow from the analytic proofs rather than from coarse finite-volume enclosures. No real TCAD data were used. The first two Euler manuscripts are not modified.

\paragraph{AI-use and contributor declarations.} OpenAI ChatGPT has been used extensively to formulate and derive the mathematical arguments, design finite checks, review and prepare this manuscript. The text is primarily AI-generated. Version-specific declarations, including the actual extent of human understanding, funding, conflicts of interest and publication permission, are the responsibility of the contributor and are to be supplied in the deposit metadata. External peer review, formal verification and comprehensive novelty assessment remain incomplete.

\end{document}